\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\one}{\mathbf{1}}
\title{Structural obstructions to Latin-square Gram matrices: alternating cycles, prime valuations and figure-eight supports}
\author{Aleksandr Gaifi\\\small ORCID: 0009-0005-1975-9900}
\date{16 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We derive necessary restrictions on balanced integral perturbations of the constant-off-diagonal Gram form of nonsingular Latin squares of even order. For integral nonsquare mean $\mu=n^2(n+1)/12$, every nonempty unit-weight alternating-cycle support is excluded by the determinant-square condition, at arbitrary cost. For weighted degree-two supports, odd prime valuations yield explicit lower bounds on squared cost. The matrix-tree theorem further excludes figure-eight supports at active-vertex count one below cost when an odd prime larger than the cost occurs to odd valuation in $\mu$. Exact computations check 480 cycle partitions, 30 figure-eight components, and the arithmetic of 33,242 admissible nonsquare-mean orders through 100,000. These restrictions do not determine the global maximum determinant.
\end{abstract}

\section{Setup}
Let $A$ be an $n\times n$ Latin square on $1,\dots,n$, $S=n(n+1)/2$, $G=AA^\top$ and $\mu=n^2(n+1)/12$. Set $m=n(n+1)(2n+1)/6-\mu$. Then $G=\mu I+mJ+E$, where $J=\one\one^\top$ and $E$ is symmetric with zero diagonal and zero row sums; if $\mu$ is integral then $E$ is integral. Indeed the diagonal of $G$ is the sum of squares of $1,\dots,n$, and $G\one=S^2\one$. For nonsingular $A$, the restriction of $G$ to $\one^\perp$ is positive definite, and
\begin{equation}\label{eq:square}
 \det G=S^2\frac{\det(\mu I+E)}{\mu}=\det(A)^2.
\end{equation}
We study necessary restrictions on $E$ using this square condition, rather than claiming sufficient conditions for realizability. Write $C=\sum_{i<j}E_{ij}^2$ and let $v$ denote the number of nonisolated vertices of the support graph. The maximum determinant problem and an explicit order-ten witness provide context \cite{oeis,witness}.

\section{Unit-weight alternating cycles}
\begin{theorem}\label{thm:unit}
Suppose $n\ge6$ is even and $\mu$ is an integer but not a perfect square. No nonsingular Latin square has $E\ne0$ with all nonzero off-diagonal entries in $\{-1,1\}$ and all nonisolated support vertices of degree two.
\end{theorem}
\begin{proof}
Each nontrivial component is a cycle with alternating edge signs, hence has length $2k\ge4$. With the two bipartition classes ordered suitably its matrix has off-diagonal blocks $I-P$ and $(I-P)^\top$, with $P$ a cyclic permutation of size $k$, up to permutations and an overall sign. The squared singular values are $\lambda_j=2-2\cos(2\pi j/k)$ for $0\le j<k$. Its contribution to $\det(\mu I+E)$ is
\[
 \mu^2\prod_{j=1}^{k-1}(\mu^2-\lambda_j).
\]
All nonzero eigenvalues $\lambda_j$ pair with $\lambda_{k-j}$ except for the single value $4$ when $k$ is even. After deleting $0$ and this possible $4$, halving multiplicities gives a Galois-invariant multiset of algebraic integers, so the paired product is an integer polynomial squared. Thus each component contributes a square, times $\mu^2$ and possibly $\mu^2-4$.
Including isolated vertices, the square class of \eqref{eq:square} for even $n$ is therefore $\mu$ or $\mu(\mu^2-4)$, according to the parity of the number of cycles whose lengths are multiples of four. The first is nonsquare by hypothesis.
Write $n=2h$; then $\mu=h^2(2h+1)/3$. Integrality implies that $\mu$ is odd or divisible by four. If odd, the three positive integers $\mu-2,\mu,\mu+2$ are pairwise coprime. Their product cannot be a square when $\mu$ is nonsquare. If $\mu=4q$, then $\mu(\mu^2-4)=16q(4q^2-1)$, where $\gcd(q,4q^2-1)=1$ and $(2q-1)^2<4q^2-1<(2q)^2$. The second square class is thus nonsquare as well, contradicting \eqref{eq:square}.
\end{proof}
\begin{corollary}
Under the hypotheses of Theorem \ref{thm:unit}, any nonzero $E$ arising from a nonsingular Latin square satisfies $v\le C-1$ and $\operatorname{rank}E\le C-2$.
\end{corollary}
\begin{proof}
Every active vertex has at least two neighbors. Thus $v\le e\le C$, where $e$ is the number of edges. Equality $v=C$ forces degree two and unit magnitude everywhere, excluded by the theorem. The all-ones vector on the active vertices belongs to the kernel.
\end{proof}

\section{Weighted degree-two supports}
Suppose instead that every nonisolated vertex has degree two and nonzero entries are integral. Zero row sums force constant alternating magnitudes $a>0$ on each cycle. The above spectral argument scales squared singular values by $a^2$. Positive definiteness gives $2a<\mu$ for cycles whose lengths are multiples of four. The square condition requires
\[
 \mu\prod_{\text{cycles of length }0\bmod4}(\mu^2-4a^2)
 \quad\text{to be a square}.
\]
Let $p$ be an odd prime with odd $e_p=v_p(\mu)$, and let $r_p\in\{1,\dots,p-1\}$ satisfy $2r_p\equiv\mu/p^{e_p}\pmod p$. At least one factor $\mu^2-4a^2$ must have odd $p$-valuation. If $v_p(a)\ne e_p$, the valuation is twice the smaller valuation, hence even. With $v_p(a)=e_p$, it is even unless $a/p^{e_p}\equiv\pm r_p\pmod p$. Consequently
\begin{equation}
 C\ge4\max_p\left[p^{e_p}\min(r_p,p-r_p)\right]^2,\qquad
 C\ge4\sum_p p^{2e_p}.
\end{equation}
For the second inequality, assign each odd-valuation prime to a component repairing its valuation. Each component has at least four edges, and its squared magnitude is at least the product of its assigned squared prime powers, which is at least their sum for distinct odd primes (with equality for a singleton). Summing gives the bound. The $2$-valuation of $\mu=(n/2)^2(n+1)/3$ is even, so nonsquare integral $\mu$ has an odd-valuation odd prime. These restrictions apply to degree-two supports only.

\section{Figure-eight support and large prime valuations}
\begin{theorem}
Under the hypotheses of Theorem \ref{thm:unit}, if an odd prime $p>C$ has odd valuation in $\mu$, any nonzero $E$ arising from a nonsingular Latin square satisfies $v\le C-2$ and $\operatorname{rank} E\le C-3$.
\end{theorem}
\begin{proof}
It remains to exclude $v=C-1$. Since $v\le e\le C$, an edge of magnitude at least two would imply $C-e\ge3$, impossible. Thus all weights are $\pm1$ and $e=C$. Zero row sums force even degrees. The excess degree above two is exactly two: one vertex has degree four and all other active vertices degree two. The components consist of alternating even cycles and one figure-eight component with two simple cycles sharing a vertex. The two cycles have matching parity, because an odd cycle contributes equal signs at the shared vertex while an even cycle contributes opposite signs.

Let $P(t)$ be the nonzero spectral factor of $\det(tI+E)$. A length-$2k$ alternating cycle has rank $2k-2$ and $|P(0)|=k^2$ for its factor. For a figure-eight of lengths $2k,2l$, choose the bipartition with the shared vertex in the row class. The off-diagonal block is, up to signs, the oriented incidence matrix of two cycles of lengths $k,l$ sharing a vertex, allowing parallel edges when either length equals two. This connected multigraph has $k+l-1$ vertices and $kl$ spanning trees. By the matrix-tree theorem its Laplacian has nonzero eigenvalue product $(k+l-1)kl$ \cite{matrix}. The signed adjacency therefore has rank $2(k+l-2)$ and nonzero spectral product of absolute value $(k+l-1)kl$.

For odd cycle lengths $a,b$, view $E$ as a signed Laplacian with weights $-E_{ij}$. Its cofactor equals the signed tree sum, which factors into the two signed cycle tree sums, each of absolute value one because the sum of alternating signs on an odd cycle is $\pm1$. The rank is $a+b-2$ and the nonzero spectral product has absolute value $a+b-1$. In both cases rank is even and every prime factor of the nonzero product is less than $C$; this persists after including other cycles.

Since $p>C$, $P(\mu)\equiv P(0)\not\equiv0\pmod p$. If $r=\operatorname{rank}E$, the square condition is that $\mu^{n-1-r}P(\mu)$ be a square. The exponent $n-1-r$ is odd, so its $p$-valuation is odd, a contradiction. The rank bound follows from the active-vertex kernel.
\end{proof}

\section{Exact computational controls}
The companion repository provides three Node.js implementations (integer arithmetic), originally executed on 16 December 2026. One checks 480 cycle partitions for even integral nonsquare means, $n\le40$, with at most 24 active vertices. A separate Newton-identity computation checks 30 figure-eight components with cycle lengths between 3 and 12 of matching parity. Neither finite check replaces the general proofs.

The weighted-cycle arithmetic census includes all even $6\le n\le100000$ with integral $\mu$: 33,242 nonsquare and 90 square cases. The larger of the two necessary cost bounds exceeds the following thresholds.
\begin{center}
\begin{tabular}{rr}\toprule
Threshold & Nonsquare-mean orders above threshold\\\midrule
18&33,242\\50&33,137\\100&33,137\\1,000&33,017\\10,000&32,744\\1,000,000&30,671\\\bottomrule
\end{tabular}
\end{center}
\begin{center}
\begin{tabular}{rrr}\toprule
$n$&$\mu$&Necessary degree-two cost\\\midrule
6&21&784\\8&48&36\\12&156&24,336\\14&245&400\\18&513&23,104\\20&700&196\\24&1,200&36\\30&2,325&311,364\\\bottomrule
\end{tabular}
\end{center}
\section{Scope, reproducibility and contribution}
The results rule out particular Gram support families and can prune determinant searches. They do not certify optimality, nor do square-compatible candidates establish realizability. The dated source, history and executable controls are preserved in the linked research repository \cite{source}; external mathematical review and historical priority remain open. The submitting contributor states that all parts were checked and understood by a human. Research and manuscript preparation involved human direction and AI-assisted derivation, computation and drafting.

\end{document}